\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,longtable,array,calc,xcolor,hyperref}

\definecolor{nav}{RGB}{19,75,91}
\hypersetup{colorlinks=true,urlcolor=nav,linkcolor=black,citecolor=nav,pdfauthor={Jiarui Zhang},pdftitle={Least mapping degrees in a profinite genus of Sol manifolds}}
\begin{document}
\begin{center}
{\small\sffamily\color{nav} PREPRINT\qquad JANUARY 2027\par}
\vspace{10pt}
{\LARGE\bfseries\color{nav} Least mapping degrees in a profinite genus\\[3pt]of Sol manifolds\par}
\vspace{8pt}
{\large \href{https://orcid.org/0009-0007-3220-6520}{Jiarui Zhang}\par}
\end{center}
\begin{abstract}
We realize finite rectangular grids by oriented Sol torus bundles with one trace and isomorphic profinite completions. The logarithm of the least nonzero absolute mapping degree between two bundles is their weighted taxicab distance. We determine the signed degrees in an initial range, keeping the two possible signs of the map on the base circle separate. A small-trace example shows why a size hypothesis is needed.
\end{abstract}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\OO}{\mathcal O}
\newcommand{\Norm}{\operatorname{N}}
\newcommand{\FD}{\mathcal D}
\newcommand{\sm}{\smallsetminus}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{example}[theorem]{Example}

\section{The family and the questions}\label{sg:intro}

Let \(q_1,\ldots,q_r\) be distinct primes congruent to \(1\bmod4\),
and let \(B_i\ge1\). Choose
\begin{equation}\label{sg:choices}
 Q=\prod_i q_i^{B_i},\qquad
 X\in\Z,\quad X>3Q^8,\quad q_i\mid X,\qquad
 D=X^2-1,\quad \alpha=X+\sqrt D.
\end{equation}
Then \(K=\Q(\sqrt D)\) is a real quadratic field,
\(\bar\alpha=\alpha^{-1}\), and \(R=\Z[\alpha]=\Z[\sqrt D]\)
is an order. Write \(\OO\) for the maximal order. No
squarefreeness condition is imposed on \(D\).
Each \(q_i\) splits in \(R\) since \(D\equiv-1\bmod q_i\) and
\(q_i\nmid4D\). Choose one of its two prime ideals \(P_i\).
The local ring \(R\otimes\Z_{q_i}\) is the product of two copies of
\(\Z_{q_i}\), by lifting the two simple roots. We order them so that
\(P_i\) imposes divisibility on the first. In particular
\(P_i\bar P_i=q_iR\), and these ideals are invertible even when
\(R\ne\OO\).

For a full lattice \(L\subset K\) let \(|L|\) be its covolume
relative to \(R\). Thus \(|uL|=|\Norm u|\,|L|\), where
\(\Norm u=u\bar u\) has a sign. Covolumes multiply on invertible
fractional ideals, as one sees using local generators. For
\(a\in\prod_i\{0,\ldots,B_i\}\) put
\[
 C_a=\prod_i P_i^{a_i},\qquad I_a=C_a^2,\qquad
 \Gamma_a=I_a\rtimes_\alpha\Z,\qquad
 M_a=(K_{\R}\times\R)/\Gamma_a .
\]
Here \(K_{\R}=K\otimes\R\), and
\((v,k)(x,t)=(v+\alpha^kx,t+k)\).
Use the orientation of \(1,\sqrt D\) followed by increasing \(t\).
The action is free and proper with compact quotient. The universal
cover is contractible. In the two real embeddings the expanding and
contracting factors are \(\alpha,\alpha^{-1}\), which gives the
standard Sol metric after rescaling height. The positive height map
is denoted \(\theta_a:\Gamma_a\to\Z\). We use the same letter for
its integral cohomology class. Our monodromy convention is
conjugation by a positive height generator.

For a sign \(\sigma=\pm1\) put \(x^+=x,\ x^-=\bar x\).
A sign superscript on a lattice acts elementwise by this rule.
An explicit exponent \(-1\) on an ideal denotes its multiplicative
inverse. Write
\[
 W_\sigma(a,b)=\prod_i q_i^{\,2|b_i-\sigma a_i|},\qquad
 H_X=2X-2.
\]
Write \(\FD(a,b)\) for the signed degrees of all continuous maps
\(M_a\to M_b\), and \(\FD_\sigma(a,b)\) for the nonzero degrees of
those pulling \(\theta_b\) back to \(\sigma\theta_a\).

\begin{theorem}\label{main}
All the groups $\Gamma_a$ have isomorphic profinite completions.
In either branch $\sigma$ the least absolute degree is $W_\sigma(a,b)$,
attained with positive sign. In particular
\[
 \log\min_{d\in\FD(a,b),\,d\ne0}|d|
       =2\sum_i |b_i-a_i|\log q_i .
\]
\end{theorem}
\begin{proof}
The degree assertion follows from Theorem~\ref{sg:small} below since
$W_+\mid W_-$. For the first assertion complete $I_a$ at each rational prime.
An invertible ideal over the resulting semilocal order is principal.
Here this is immediate from the two split factors at the $q_i$ and the unit
ideal elsewhere. Taking local generators gives a continuous
$\alpha$-equivariant isomorphism $\widehat R\to\widehat I_a$ of
additive groups. Moreover the completion of $\Gamma_a$ is precisely
$\widehat I_a\rtimes\widehat\Z$. Indeed any map to a finite group
kills $mI_a$ and some positive power of the height generator. Take
a multiple $l$ of this power's exponent such that $\alpha^l$ acts
trivially modulo $mI_a$. The resulting quotients
$(I_a/mI_a)\rtimes(\Z/l\Z)$ are cofinal and give the asserted limit.
\end{proof}

\paragraph{Relation to earlier work.}
Funar \cite{sgFunar} gives indistinguishable families of torus bundles,
and Nery \cite{sgNery} treats profinite genus through ideal classes.
Sun, Wang and Wu \cite{sgSWW} study self-mapping degrees, and
Tian, Wang and Wang \cite{sgTWW} relate coverings to arithmetic
and achirality. Our question is the exact minimum between different
members of one prescribed grid. We compare profinite completions
only and make no assertion about integral cohomology diagrams of covers.

\section{All maps of nonzero degree}\label{sg:degrees}

\subsection{Affine representatives}

For a hyperbolic \(A\in\SL_2(\Z)\) of trace \(>2\) denote its
oriented torus bundle by \(M(A)\), in the same quotient convention.
The abelianization of its group is
\(\Z\oplus\Z^2/(A-1)\Z^2\). Any homomorphism to \(\Z\) therefore
kills the fibre. For \(M_a\), the order of the second summand is
\(|\Norm(\alpha-1)|=H_X\).

\begin{lemma}\label{sg:affine}
Suppose \(A,B\) have the same trace \(>2\). Every nonzero-degree
map \(M(A)\to M(B)\) is homotopic to a covering. Its homomorphism on
fundamental groups, up to target conjugacy, has the form
\[
 (x,0)\longmapsto(Fx,0),\qquad (0,1)\longmapsto(v,\sigma),
 \qquad FA=B^\sigma F,
\]
where \(F\) is integral of full rank, \(v\in\Z^2\), and
\(\sigma=\pm1\). Each such triple occurs, with degree
\(\sigma\det F\).
\end{lemma}
\begin{proof}
The image has finite index. Otherwise the map lifts to a connected
noncompact oriented three-manifold, whose ordinary top homology
vanishes. The height on the image has nonzero image \(k\Z\), and
the fibre maps into the fibre by the abelianization calculation.
Its image is the intersection of the full image with the target
fibre, so \(F\) has full rank. The relation gives \(FA=B^k F\).
The larger absolute eigenvalue of \(B^k\) is the \(|k|\)-th power
of that of \(A\), forcing \(|k|=1\).
Choose \(z\in\R^2\) satisfying \((1-B^\sigma)z=v\). Then
\((x,t)\mapsto(Fx+z,\sigma t)\) is equivariant and descends to
the desired covering. The sign uses the indicated product
orientation. Since the target is aspherical, conjugacy of the
induced homomorphisms suffices for free homotopy.
\end{proof}
\subsection{Norm forms and their signs}

For the pair \(a,b\), the intertwining relation in
Lemma~\ref{sg:affine} makes \(F\) multiplication by \(u\) after
\(x\mapsto x^\sigma\), since \(K=\Q[\alpha]\).
Its exact integrality condition is
\(u\in I_b(I_a^\sigma)^{-1}\). Field conjugation has determinant
\(-1\), so its sign cancels the reversal of the base. In either
branch the degree is
\begin{equation}\label{sg:signdegree}
 \delta=\Norm(u)\,|I_a|/|I_b|.
\end{equation}
For each \(i\) write \(e_i=2(b_i-\sigma a_i)\), and put
\begin{equation}\label{sg:J}
 J=\prod_i P_i^{(e_i)_+}\bar P_i^{(-e_i)_+},\quad
 W=|J|=W_\sigma,\quad
 H=\left(\prod_i q_i^{(-e_i)_+}\right)
 \begin{cases}1&\sigma=+,\\ |I_a|&\sigma=-.\end{cases}
\end{equation}
Indeed \(\bar I_a=|I_a|I_a^{-1}\), so
\(H I_b(I_a^\sigma)^{-1}=J\) and \(W=H^2 |I_b|/|I_a|\).
Consequently
\begin{equation}\label{sg:norm}
 \boxed{\ \FD_\sigma(a,b)=
 \{\Norm(t)/W:0\ne t\in J\},\qquad t=Hu.\ }
\end{equation}
The full degree set is the union of these two sets and zero.
Interchanging \(a,b\) conjugates \(J\) in the positive branch
and fixes it in the negative branch, leaving both spectra unchanged.

For \(W>1\), lift the appropriate roots of \(D\) at the split
primes and combine them to \(r_J\bmod W\). With \(r_J=0\) for
\(W=1\), one has
\[
 J=\{x+y\sqrt D:x+r_J y\equiv0\bmod W\},\qquad
 J\cap\Z=W\Z .
\]
The primitive integral form on the basis \(W,-r_J+\sqrt D\) is
\begin{equation}\label{sg:form}
 f_J(s,y)=Ws^2-2r_Jsy+\frac{r_J^2-D}{W}y^2 .
\end{equation}
It has nonsquare discriminant \(4D\), and
\(\gcd(W,2r_J)=1\) when \(W>1\).
These assertions also apply to products of single-sided prime powers
with odd exponents.

\subsection{An initial range of small degrees}

\begin{lemma}[Reduction by a specified unit]\label{sg:balance}
If \(0\ne t\in R\) satisfies \(|\Norm(t)|<D/\alpha\), then
\(t=m\alpha^j\) for an integer \(m\ne0\) and \(j\in\Z\).
In particular the conclusion holds for \(|\Norm(t)|\le Q^8\).
\end{lemma}
\begin{proof}
Multiplication by an integral power of \(\alpha\) puts the ratio
of the two real absolute values in \([\alpha^{-1},\alpha]\).
Each is at most \(\sqrt{\alpha|\Norm t|}\). The absolute value
of the \(\sqrt D\)-coefficient is then at most
\(\sqrt{\alpha|\Norm t|/D}<1\), so it vanishes. Use
\(\alpha<2X\) and \eqref{sg:choices} for the last assertion.
\end{proof}

\begin{theorem}\label{sg:small}
For \(0<|\delta|\le Q^8/W_\sigma\) one has
\[
 \delta\in\FD_\sigma(a,b)
 \quad\Longleftrightarrow\quad
 \delta=W_\sigma z^2,\quad z\in\Z\sm\{0\}.
\]
The least absolute degree is \(W_\sigma\).
Without the branch label the nonzero spectrum through absolute
degree \(Q^4\) consists exactly of \(W_+\) times positive squares
in that range.
\end{theorem}
\begin{proof}
Use Lemma~\ref{sg:balance} in \eqref{sg:norm}. The unit and
its inverse preserve \(J\). Thus \(m=Wz\), and every such \(m\)
occurs. Since \(W_+\mid Q^2,\ W_-\mid Q^4\), the least candidate
lies in the stated range. Finally
\(W_-/W_+=\prod_i q_i^{4\min(a_i,b_i)}\) is a square.
\end{proof}

Distinct vertices have no isomorphic fundamental groups, since
such an isomorphism of aspherical manifolds induces a homotopy
equivalence. No vertex admits an orientation reversing self-homeomorphism.
Reversal of the height alone is less restrictive and costs \(W_-(a,a)\).

\begin{example}[Why a large trace is imposed]
Keeping just splitting and divisibility would be insufficient.
Take \(X=q=5,\ B=1,\ D=24\) outside \eqref{sg:choices},
with \(P\) selected by \(2\bmod5\). Its lifted root modulo
\(25\) is \(7\). The element \(7-\sqrt{24}\) lies in \(P^2\)
and has norm \(25\), giving positive degree one from \(0\) to
\(1\) in \eqref{sg:norm}, despite \(W_+=25\).
\end{example}

\section*{Verification and provenance}
\begingroup\small
Lean checks the last real inequality of the unit reduction and the integer minimum after divisibility. Python checks integral bases and determinants of explicit maps, finite congruence witnesses, and the small-trace example. The classification of maps and the existence of the balancing unit power are not formalized.

This article revises part of an \href{https://github.com/jiaruiz077-cloud/F06-math-/blob/eb1abbad001626aefbad6d93f129b25c25698d3f/73-Mapping-Degrees-and-Common-Covers-in-One-Profinite-Genus.pdf}{earlier public preprint}. Generative AI contributed substantially to the mathematical arguments and writing. OpenAI Codex assisted with literature comparisons, revision, Lean proofs and finite checks. A Gemini-assisted review informed the scope of verification. The attached proofs were written separately. No external peer review is claimed.\par\endgroup

\end{document}